\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[margin=30mm,top=29mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{array,xcolor}
\definecolor{ink}{RGB}{22,66,94}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{example}{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\om}{\omega}

\newcommand{\g}{\gcd}

\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{\texttt{hexagon:#1}}}
\newcommand{\lean}[1]{{\small\texttt{#1}}}
\allowdisplaybreaks
\title[Signed changes and Lambert sums]{Signed Changes on Prime-Factor Layers\\ and the Irrationality of Lambert Sums}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{}
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\begin{abstract}
We give an explicit set $E$ of natural density one on which the coefficients of the Lambert series $\sum_{n\ge1}f(n)/(b^n-1)$ may be chosen arbitrarily among bounded integers, including negative integers. Fixing $f(n)=1$ off $E$ forces irrationality in every integer base $b\ge2$. In particular, the full Lambert sum lies outside the rational span of $1$ and all subseries supported on $E$. We take $E=\{n\ge16:\Omega(n)>\sqrt{\log\log n}\}$, where $\Omega$ counts prime factors with multiplicity.

More generally, compare $f$ with a bounded nonnegative integer rule on the ordered colours and exponents of the prime factors. If the sum is rational and $f$ has infinite support, then for some $s\in\N$, $0<\eta<1$ and $C>0$, the discrepancies with $\Omega(n)\le s$ in $(Y^\eta,Y]$ have reciprocal sum at least $\exp(-C(\log\log Y)^2)$ for every sufficiently large $Y$. The proof controls cancellation by choosing successive groups of primes so that every new mixed divisor contributes nonnegatively.
\end{abstract}
\maketitle

\section{Signed changes on fixed prime-factor layers}\label{examples}
For an integer $b\ge2$ and a bounded integer sequence $f$ on $\N=\{1,2,\ldots\}$, write
\[
 L_b(f)=\sum_{n\ge1}\frac{f(n)}{b^n-1},\qquad
 S_b(A)=L_b(\ind_A),\qquad F_f(m)=\sum_{d\mid m}f(d).
\]
How many coefficients of the full Lambert sum must one fix to force irrationality? For every $b\ge2$, the same explicit set of natural density zero suffices. Write $\Omega(n)$ for the number of prime factors counted with multiplicity and put
\[
 E=\{n\ge16:\Omega(n)>\sqrt{\log\log n}\}.
\]
Keep $f(n)=1$ on $\N\setminus E$. On $E$ one may delete terms, reverse their signs or assign arbitrary integer coefficients subject only to a common bound. In every case $L_b(f)$ is irrational. In fact, Corollary~\ref{indep} gives
\[
 S_b(\N)\notin\operatorname{span}_{\Q}
       \bigl(\{1\}\cup\{S_b(A):A\subseteq E\}\bigr).
\]
The distinction is the presence of the full sum. Earlier results already exclude rational values for infinite subseries supported on $E$, even with bounded signed weights, as we explain below. A relation involving $S_b(\N)$ leaves a nonzero constant coefficient outside $E$ after denominators are cleared. Its support can contain every integer. We therefore study where the coefficients \emph{differ} from a prescribed rule.

Erd\H os Problem~257 asks whether $S_2(A)$ is irrational for every infinite $A$ \cite{problem}. The unrestricted question remains open. Our hypothesis concerns the changes on each fixed range $\Omega(n)\le s$. Although $E$ has density one, it meets each such range in only finitely many integers.

\subsection*{The general criterion}
Write $\om(n)$ for the number of distinct prime factors and $\tau(n)$ for the number of positive divisors. All logarithms are natural unless marked otherwise. Let $\mathcal E$ consist of those $Z\subseteq\N$ for which
\begin{equation}\label{layers}
 \#\{n\le x:n\in Z,\ \Omega(n)\le s\}
 \le x\exp\big(-c(\log\log x)^2\big)
\end{equation}
for every fixed positive integer $s$, every $c>0$ and all sufficiently large $x$ depending on $Z,s,c$. No uniformity in $s$ is required. The class is closed under subsets and finite unions, as seen by applying \eqref{layers} with $c+1$ to each set in a union.

Colour the primes with $q$ colours, $q<\infty$. If $n=p_1^{e_1}\cdots p_r^{e_r}$ with $p_1<\cdots<p_r$ and $e_i>0$, its ordered data are
\[
             ((\chi(p_1),e_1),\ldots,(\chi(p_r),e_r)).
\]
The list is empty at $1$. An ordered rule is a function of this list. There is no computability or periodicity hypothesis on the colouring or the rule.

\begin{theorem}[Signed changes]\label{weighted}
Let $f_0$ be a bounded nonnegative integer sequence given by an ordered rule. Let $f$ be bounded and integer-valued, with $\{n:f(n)\ne f_0(n)\}\in\mathcal E$. For every integer $b\ge2$,
\[
                 L_b(f)\in\Q\quad\Longleftrightarrow\quad
                 f\text{ has finite support}.
\]
\end{theorem}
Only the reference sequence must be nonnegative. Allowing arbitrary signed reference sequences would include the M\"obius function $\mu$, for which $F_\mu(m)=\ind_{\{1\}}(m)$ and $L_b(\mu)=1/b$.

\subsection*{Discrepancies at every large scale}
Proposition~\ref{windows} gives a quantitative obstruction to rationality. Let $f_0$ be as in Theorem~\ref{weighted} and let $f$ be any bounded integer sequence of infinite support. If $L_b(f)$ is rational, there are fixed $s\in\N$, $0<\eta<1$ and $C>0$ such that
\[
 \sum_{\substack{Y^\eta<n\le Y,\ \Omega(n)\le s\\ f(n)\ne f_0(n)}}\frac1n
 \ge \exp\bigl(-C(\log\log Y)^2\bigr)
 \qquad\text{for every sufficiently large }Y.
\]
The same $s$ and $\eta$ work at every such scale. Thus even when the global count in \eqref{layers} fails, agreement with the rule throughout occasional sufficiently long intervals can force irrationality. For instance, if $Y_j\to\infty$ and $f(n)=1$ on every $(Y_j^{1/j},Y_j]$ for $j\ge2$, then $L_b(f)$ is irrational whatever bounded integer values are assigned elsewhere. For $j>1/\eta$ the entire interval tested at $Y=Y_j$ lies inside the interval of agreement.

\subsection*{Linear independence}
\begin{corollary}\label{indep}
Fix $b\ge2$ and let $f_0$ be as in Theorem~\ref{weighted}. Let $(g_i)_{i\in I}$ be bounded integer sequences, each supported on a member of $\mathcal E$. Assume either $\operatorname{supp}f_0\notin\mathcal E$ or that infinitely many $n$ satisfy $f_0(n)\ne0$ and $g_i(n)=0$ for every $i$. Then
\[
 L_b(f_0)\notin\operatorname{span}_{\Q}\bigl(\{1\}\cup\{L_b(g_i):i\in I\}\bigr).
\]
Moreover $1,L_b(f_0)$ and all the $L_b(g_i)$ are linearly independent over $\Q$ if and only if every nontrivial finite integral combination of the $g_i$ has infinite support.
\end{corollary}
\begin{proof}
Clear denominators. If the coefficient of $f_0$ is nonzero, reverse all signs if necessary to make it positive. The resulting sequence has infinite support. Under the first hypothesis, finite support would put $\operatorname{supp}f_0$ inside a finite union of exceptional sets and a finite set. Under the second hypothesis the combination is nonzero at each of the indicated indices. Apply Theorem~\ref{weighted} with the scaled reference. For a relation without $f_0$, apply the theorem with zero reference. A finite support combination gives a rational number and hence a relation with $1$.
\end{proof}

\subsection*{The density-one example}
For the set $E$ in the opening example, finiteness on each fixed range $\Omega(n)\le s$ gives $E\in\mathcal E$. Choose an integer uniformly from $[1,\lfloor x\rfloor]$ and count its distinct prime divisors up to $y=x^{1/4}$. This count has mean $S+O(y/x)$ and variance at most $S+O(y^2/x)$, where $S=\sum_{p\le y}1/p$. Indeed individual divisibilities have probability $1/p+O(1/x)$ and different prime pairs have probability $1/(pq)+O(1/x)$. The product estimate in Lemma~\ref{divavg} gives $S=\log\log y+O(1)$ on taking logarithms. The gap between this mean and $\sqrt{\log\log x}$ is asymptotic to $\log\log x$. Chebyshev's inequality thus bounds the proportion outside $E$ by $O(1/\log\log x)$, since the count is at most $\Omega(n)$.

Every sufficiently large prime lies outside $E$. Hence the second hypothesis of Corollary~\ref{indep} holds with $f_0=1$ for the family of \emph{all} bounded integer sequences supported on $E$. This proves the span exclusion stated at the outset. For an explicit linearly independent family, partition $E$ by exact $2$-adic valuation into $E_j$, $j\ge0$. Each $E_j$ has density $2^{-j-1}$. The family
\[
           1,\quad S_b(\N),\quad S_b(E_0),\quad S_b(E_1),\quad\ldots
\]
is linearly independent over $\Q$, since every nontrivial finite integral combination of the indicators of the disjoint $E_j$ has infinite support. Only finite relations are at issue. The sum of all the $S_b(E_j)$ converges to $S_b(E)$.

\subsection*{Relation to earlier work}
Erd\H os proved irrationality for the full sum \cite{erd48} and later studied pairwise coprime exponents with summable reciprocals \cite{erd68}. Borwein gave quantitative estimates for a family including the full sum \cite{bor}. The prime case at base two is equivalent to irrationality of $\sum_{m\ge1}\om(m)2^{-m}$. Pratt obtained a conditional result \cite{pratt}. Tao and Ter\"av\"ainen proved it unconditionally and discussed the prime-power variant \cite[Theorem 1.3]{tt}. Kova\v c and Tao study related series with shifts in the denominators \cite{kt}.

The nearest earlier support result of the author \cite[Corollary 2(2)]{small} concerns indicator sequences. Writing $\log_{[j]}$ for the $j$-fold iterated logarithm, it permits every sufficiently large selected $n$ to satisfy either
\[
 \om(n)\le c\sqrt{\log_{[4]}n}\qquad\text{or}\qquad
 \Omega(n)\ge(\log\log n)^\xi
\]
for fixed $0<c<\sqrt{2/\log 2}$ and $\xi>0$. In particular it already gives irrationality for an infinite unsigned support contained in the example $E$ above. It does not address a signed relation between that support and the full series. Conversely, arbitrary choices on the low range may include an entire layer of primes and need not satisfy \eqref{layers} relative to the zero rule.

There is also overlap with the signed witness theorem of \cite[Theorem 3]{patterns}. For example, if a support meets every fixed $\Omega$-layer in a finite set, that theorem already gives irrationality for bounded signed coefficients of infinite support. Indeed, if the sum were rational, use its parameters $\gamma,\beta$ and take its integer $K=K(X)$ tending to infinity sufficiently slowly. For each fixed $K$ the part of the support with $\Omega(d)\le U=\exp(K^\beta)$ is finite. Choose increasing thresholds $X_K$ so that $K\le\log\log X_K$ and $X_K^{1/U}$ exceeds its maximum, taking the maximum of the empty set as zero. Use $K$ on $[X_K,X_{K+1})$. The required witness $X^{1/U}<d\le3X$ cannot exist. This covers the relations involving just $1$ and the $S_b(E_j)$ in the displayed family. A relation involving the full sum can have nonzero coefficients at every prime and across all fixed layers. Existence of one witness does not exclude such a relation.

For the zero reference, twinheterodox \cite[Theorem 1]{thin} gives the finite-support criterion under $\sum_n|f(n)|/n<\infty$. That hypothesis allows unbounded coefficients but excludes the indicator of a density-one set. The concentration theorem \cite[Theorem 2]{large} already rules out certain nonnegative rational sums carried by sets in $\mathcal E$. Its first theorem covers every infinite Boolean selection at sufficiently large bases. Signed relations require a separate argument.

At base two, twinheterodox \cite[Theorem 3]{blocks} proves irrationality and nonnormality for signed sums of overlapping finite blocks $d_i,2d_i,\ldots,B_i d_i$ with infinite surviving support. The weight condition implies $\sum_i 1/d_i<\infty$. The support thus has density zero, since the first $m$ blocks are finite and the rest cover at most $x\sum_{i>m}1/d_i$ indices through $x$.

Even a sparse support can fall outside this theorem. Only finitely many blocks have step one. Beyond their endpoints, every prime $p$ with $f(p)\ne0$ must itself be a step, so $\sum_{p:f(p)\ne0}1/p<\infty$. Fixing $f=1$ off $E$ gives the opposite conclusion. So does the interval example after Proposition~\ref{windows}. For each fixed $0<\eta<1$ its prescribed intervals eventually contain $(Y_j^\eta,Y_j]$, where the prime reciprocal sum tends to $\log(1/\eta)$ by Mertens' theorem. Even when the block theorem applies to $f-f_0$, irrationality of the difference alone leaves open a rational relation with $L_2(f_0)$.

A different consequence of \cite[Section 6]{recovery} is worth distinguishing. Taking the countable target set to be $\Q$ gives a suitably chosen sparse set $U$ on which every bounded integral sequence of infinite support with rational sum must be nonzero with positive lower relative density. Thus an infinite support confined to $\N\setminus U$ already forces irrationality, even for signs. Here the exceptional sets are specified by \eqref{layers}, and the coefficients outside such a set may follow a nonzero rule. In the full-sum example they equal one, so the requirement of many nonzero observations alone cannot yield the conclusion.

For Boolean coefficients without changes the ordered-rule assertion follows from \cite[Theorem 1]{patterns}. The proof there also provides many samples for each of a family of binary words. This permits sparse errors to be discarded by a multiple count. For periodic backgrounds at base two, \cite[Corollary 4]{variation} already covers Boolean changes with a power saving, by testing the disagreement between $n$ and $pn$ for each fixed prime $p$. The power-class results of \cite{power} permit $X^{o(1)}$ edits to each original class through $X$. Their signed variation bound concerns differences under $n\mapsto p^r n$. A change on $E$ can affect both arguments, and \eqref{layers} alone gives no small bound on the number of such differences over all $n$.

\subsection*{Proof strategy}
The obstacle is cancellation when new primes enter a divisor sum. We start from the two-cut argument of \cite[Lemma 5]{patterns}. A positive coefficient at a new product gives no control over the signs at divisors mixing old and new primes. In Lemma~\ref{clean} we multiply each candidate by the product of \emph{all} previously chosen factors before testing its divisors for exceptions. This makes every new mixed contribution nonnegative while allowing the original fixed contribution to have either sign. We then choose a product of minimum length reaching a prescribed height. Counting the contributions with a nontrivial prime part separately from the fixed contribution gives both a lower and an upper bound after adjoining a cofactor.

The final argument combines the coincident shifts of \cite{small} with the word construction of \cite[Section 5]{patterns}. We place the distinguishing terms at the first depth after a block. At earlier depths many rows share the same cofactor. Its ordered prime colours suffice to evaluate all variable contributions, giving too few possible blocks. The proofs of the product construction and the two sieve lemmas are self-contained. We cite the earlier constructions to trace the origin of the ideas.

\section{Integer tails and exceptional divisors}\label{grid}
Suppose henceforth that $f$ satisfies Theorem~\ref{weighted}, has infinite support and $DL_b(f)\in\Z$ with $D$ a positive integer. Put $B=\sup_n|f(n)|$ and $Z=\{n:f(n)\ne f_0(n)\}$. Expanding the geometric series and summing over multiples gives
\[
 L_b(f)=\sum_{m\ge1}b^{-m}F_f(m),\qquad
 U(m)=D\sum_{j\ge1}b^{-j}F_f(m+j)\quad(m\ge0).
\]
Absolute convergence follows from $|F_f(y)|\le B\tau(y)\le By$ and the same bound for $F_{|f|}$. We have $U(0)=DL_b(f)$ and $U(m+1)=bU(m)-DF_f(m+1)$, so $U(m)$ is integral. In particular, writing $T_K(m)=D\sum_{j>K}b^{-j}F_f(m+j)$, we obtain
\begin{equation}\label{residue}
 T_K(m)\equiv -D\sum_{j=1}^K b^{-j}F_f(m+j)\pmod 1.
\end{equation}
Thus the first $K$ counts determine the fractional part of the tail, including when that tail is negative.

\subsection*{Counting multiples}
For fixed $P\in\N$, $s\in\N$, $\eta>0$ and $C>0$ we have
\begin{equation}\label{layercost}
 X\sum_{\substack{X^\eta<d\le3PX\\d\in Z,\ \Omega(d)\le s}}\frac1d
 =o\big(X\exp(-C(\log\log X)^2)\big).
\end{equation}
On $(y,2y]$ with $y\ge X^\eta$ the reciprocal sum is at most $2\exp(-c(\log\log X^\eta)^2)$ by \eqref{layers}. There are $O_P(\log X)$ intervals. Since $\log\log X^\eta=\log\log X+\log\eta$, taking $c>C$ proves the estimate. If an integer $y$ between $1$ and $3X$ is injective in a parameter, at most $3PX/d$ parameter values have $d\mid Py$. We may therefore exclude all large exceptional divisors of $Py$ at negligible cost whenever $\Omega(Py)$ is bounded independently of $X$.

\subsection*{Sieve estimates used in the proof}

Put $\lambda=1/200000$. At scale $P$ with $1\le M\le(\log P)^{1/10}$, let
\[
 J=\lceil100\log\log P\rceil,\qquad z_j=P^{\lambda/(Mj^4)}
 \quad(1\le j\le J).
\]
On an interval of at least $P^{0.98}$ consecutive integers $u$, consider
$y_i(j)=n_*+Wu+h_i(j)$ with $W>0$ and fixed integral shifts. For each $i\le M$, $j\le J$, exclude divisibility by any prime $p\nmid W$ with $2Mj<p\le z_j$. By Lemma~\ref{band} in the appendix the surviving proportion is at least $\exp(-C M(\log\log P)^2)$ for an absolute $C$. Under the uniform distribution on the survivors a given residue modulo $l$ has probability
\[
 \ll 2^{\om(l)}/l+P^{-3/4},
\]
where $\om$ counts distinct prime factors. If $1\le y_i(j)\le3P$ for $1\le j\le\sqrt P$, then, with $G=\g(y_i(j),W)$ independent of $u$ and $w=y_i(j)/G$,
\begin{equation}\label{averages}
 \E\tau(w)\ll(\log P)^2\quad(j\le\sqrt P),\qquad
 \E\tau(w)\ll \tau(G)^2 M^4j^{10}\quad(j\le J)
\end{equation}
where $\tau(G)^2$ may be dropped when $\g(w,W)=1$ throughout, by Lemma~\ref{divavg}. We also apply Lemma~\ref{band} directly to residue classes. In particular one may forbid up to $\min(M,p/2)$ classes at each prime $p\le z_1$ without any restriction on the sizes of affine forms.

\section{Building products without negative mixed terms}
Call the part of an integer supported on $W$ the product of its full prime powers at primes dividing $W$. This part can exceed the gcd with $W$.
\begin{lemma}[Products avoiding negative terms]\label{clean}
Suppose $f$ is bounded, integral, of infinite support, and nonnegative off $Z\in\mathcal E$. If $DL_b(f)\in\Z$ for a positive integer $D$, there are fixed positive integers $a,t_0$ such that for every cutoff $z$ and every positive integer $t$ one can find a squarefree $v$ on primes above $\max(z,a)$ with
\[
 \om(v)\le t_0t,\qquad F_f(av)-F_f(a)\ge t,\qquad
 f(u w)\ge0\quad(u\mid a,\ 1<w\mid v).
\]
\end{lemma}
\begin{proof}
We adapt the two-cut argument of \cite[Lemma 5]{patterns}. The extra requirement is to control every mixed product with previously selected primes. The supply of individual nonzero coefficients alone would not suffice.

Write $B=\sup|f|$ and fix a positive integer $j_0$ with $DBb^{-j_0}<1/4$. Choose an integer $R>j_0$ large as specified below. Choose the least support index $d$ having any exact prime power $p^k>(4R+1)^2$. Such an index exists, since every integer all of whose prime powers are at most $H_0=(4R+1)^2$ divides $H_0!$. Fix one such prime power of $d$. Every divisor of $d$ that does not divide $d/p$ has this same exact power, so all proper divisors in the difference have coefficient zero. Thus
\[
                 F_f(d)-F_f(d/p)=f(d)\ne0.
\]
Let $W$ have primes those dividing $d$ or at most $4R$, with exponents $\nu_\ell(d)+1$. We compare cuts $m$ and $m+u$, with $u>0$ fixed after the congruences are chosen. At $\ell\mid W$ other than $p$, prescribe
\[
 m+j_0\equiv\ell^{\nu_\ell(d)}\pmod{\ell^{\nu_\ell(W)}},
 \qquad u\equiv0\pmod{\ell^{\nu_\ell(W)+A_1}} .
\]
Here $A_1$ is chosen after $W$. At $p$ prescribe $m+j_0,m+u+j_0$ congruent to $p^{k-1},p^k$ modulo $p^{k+1}$ if $k\ge2$. If $k=1$, prescribe $m\equiv0$ and $m+u+j_0\equiv p$ modulo $p^2$. These are compatible by the Chinese remainder theorem. At $j_0$ the parts supported on the primes of $W$ are exactly $d/p,d$. At the other depths through $R$ the two $p$-valuations agree, since $p^{k-1}>4R$ for $k\ge2$ and $p>4R$ for $k=1$.

Apply Section~\ref{grid} at scale $X$ with two rows, writing $m$ as the chosen residue plus $W$ times the progression parameter. Sift the two rows $y=m+j,m+u+j$ for $X<m\le3X/2$ in the prescribed class modulo $W$. For $j>R$, writing $h=j-j_0$, one has
\[
                         \g(y,W)\mid h^3(h+1)j^2.
\]
At $\ell\ne p$ with $e=\nu_\ell(d)>0$, the capped valuation is $\nu_\ell(h)$ if this is less than $e$, and otherwise at most $e+1\le2e$. Primes outside $d$ cost at most the squarefree part of $h+1$. For $k\ge2$ the cap at $p$ is $k+1\le3(k-1)$, giving at most $3\nu_p(h)$ by the same argument. For $k=1$ use $j^2$ on the first row and $h^2$ on the second.

Lemma~\ref{divavg} gives $\E |F_f(y)|\ll B j^{28}$ for $R<j\le J$, using $\tau(\g(y,W))^3$ and the displayed bound. The implied constant is independent of $d,W,u$. For $J<j\le\sqrt X$ use $O(B\tau(W)(\log X)^2)$, and thereafter $O(B(3X+j))$. The latter two weighted sums tend to zero at fixed $W,u$. Thus we may choose $R$ before $d$ so that, with probability at least $7/8$, the sum of the two absolute tails after $R$, weighted by $Db^{-j}$, is less than $Db^{-j_0}/2$ for large $X$.

For $\ell\mid W$ other than $p$, divisibility of $m+j$ by $\ell^{\nu_\ell(W)+A_1}$ costs at most one residue class of the progression parameter modulo $\ell^{A_1}$. Lemma~\ref{band} makes the union through $R$ have probability below $1/8$ for $A_1$ large enough, then $X$ large. The slope remains $W$. Outside this event the two parts supported on $W$ agree through $R$ except at $j_0$, and all are at most $R_*=W^{A_1+1}$.

Every outside prime at these early positions exceeds $X^\eta$ for $\eta=\lambda/(2R^4)$, by the sieve. For $p\nmid W$ the condition $p^2\mid y$ imposes one class modulo $p^2$ on the progression parameter. By Lemma~\ref{band} the probability of a square among these outside primes is
\[
 \ll_R\sum_{X^\eta<p\le\sqrt{3X}}(p^{-2}+X^{-3/4})
 \ll_R X^{-\eta}+X^{-1/4}.
\]
The outside part is then squarefree and has at most $t_0=\lceil2/\eta\rceil$ prime factors since $y\le3X$. For any fixed $P$ discard also the samples for which some early $Py$ has a divisor in $Z$ above $X^\eta$. For the samples still under consideration every divisor of $Py$ has at most $\Omega(P)+\lfloor\log_2 R_*\rfloor+t_0$ prime factors. Thus \eqref{layercost} makes the discard negligible compared with the sieve lower bound in Lemma~\ref{band}, whose proof gives $X\exp(-C(\log\log X)^2)$ survivors for fixed data.

On a remaining sample, if only divisors supported on $W$ contributed at early positions, the difference of the two integer tails would be $Db^{-j_0}f(d)$ up to an error less than $Db^{-j_0}/2$. Its absolute value would lie strictly between zero and one. Hence some divisor $a'v'$ contributes, where $a'\le R_*$ is supported on $W$ and $v'>1$ is a squarefree product of outside primes. Its coefficient is positive since $a'v'\mid Py$ and $a'v'>X^\eta$.

We can take a single $a$ for every previous product $P$ and cutoff $z$. Call $w$ a witness for $(a,P,z)$ when it is squarefree, $w>1$, $\Omega(w)\le t_0$, all its primes exceed $z$, $f(aw)>0$, and
\[
      f(uv)\ge0\qquad (u\mid aP,\quad 1<v\mid w).
\]
For any $P,z$ the preceding argument gives a witness for some $a\le R_*$ by taking $X^\eta>\max(P,R_*,z,R)$. Indeed $uv\mid Py$ and $uv>X^\eta$. If each $a$ failed for some $(P_a,z_a)$, take $P=\prod_{a\le R_*}P_a$ and $z=\max_{a\le R_*}z_a$. A witness at this pair is also one at $(P_a,z_a)$ for the same $a$, a contradiction.

Fix this $a$. Start with $x=1$. At each step take $P=x$ and choose a witness $w$ above $\max(z,a,x)$. Replace $x$ by $xw$. The product stays squarefree. Every new divisor of $axw$ outside the divisors of $ax$ has the form $uv$ in the display, so contributes nonnegatively. In particular $aw\nmid ax$ and its contribution is at least one. The old divisors keep their coefficients. After $t$ steps the increase is at least $t$ and at most $t_0t$ primes have been used.
\end{proof}

\subsection*{A minimum-length product}
Fix $a$ as above and put $A_0=B\tau(a)$. For a cutoff $z>a$ call a squarefree product $x$ of primes above $z$ admissible if $f(uw)\ge0$ whenever $u\mid a$ and $w>1$ divides $x$. Every divisor of an admissible product is admissible. Since $(a,x)=1$, the mixed divisors are exactly the divisors of $ax$ that do not divide $a$. The relevant nonnegative quantity is
\[
 G(x)=F_f(ax)-F_f(a)=\sum_{u\mid a}\sum_{\substack{w\mid x\\w>1}}f(uw).
\]
In particular $G$ is nondecreasing under divisibility among admissible products, even if $F_f(a)<0$.

\begin{lemma}\label{min}
For every integer $t\ge1$ and cutoff $z>a$, choose an admissible $v$ with $G(v)\ge t$ minimizing $s=\om(v)$. Then $1\le s\le t_0t$. If $vw$ is admissible with $(v,w)=1$ and $\om(w)\le L$, then
\begin{equation}\label{bound}
 t-A_0\le F_f(avw)\le A_0+(t+A_0)(1+s+L)^{L+1}.
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{clean} supplies an admissible product with $G\ge t$ using at most $t_0t$ primes. The empty product has $G(1)=0$. Now $G(x)<t$ for every admissible $x$ with fewer than $s$ primes, including products involving new primes. For $\om(x)\ge s$,
\[
 G(x)\le A_0+\sum_{p\mid x} G(x/p).
\]
The contribution with full prime part $x$ costs at most $A_0$. Every other nonempty part omits at least one prime and its contribution is nonnegative. Inducting from size $s-1$ to $s+L$ gives $G(x)\le(t+A_0)(1+s+L)^{\om(x)-s+1}$ in this range. Use $G(vw)\ge G(v)$ and $|F_f(a)|\le A_0$.
\end{proof}

\section{Rows with common early arguments}\label{rows}
We now choose a large integer $K$ and put $\kappa=K+1$. Restrict to the infinite progression
\[
        \kappa+1\equiv a\pmod {a\operatorname{rad}(a)},
\]
where $\operatorname{rad}(a)$ is the product of its distinct prime divisors. This will prescribe the small part at depth $\kappa$. Put
\[
 t=\lceil e^{K^{1/4}}\rceil,\qquad L=\lceil K^{1/3}\rceil,\qquad H=t^2.
\]
The number of rows $M$ below satisfies $\log M=O((\log K)^3)$. In particular $M=t^{o(1)}$. The constants $a,t_0,D,B,b,q$ are fixed before $K$. All progressions and products will be fixed before the final scale $X$ tends to infinity.

\subsection*{An array of affine shifts}

For each power of two $T$ from $1$ through the first power at least $2K+1$, take $\lceil100\log(K+1)\rceil$ independent places of size $T$. Number all places from $0$ to $l-1$. Each string $i=(x_r)_r$ with $1\le x_r\le T_r$ gives one row. Their number $M$ satisfies $\log M=O((\log K)^3)$. Set $Q=10^4(H+1)(K+1)^2$ and
\[
 U_i=2\sum_r Q^r x_r,\qquad V_i=\sum_r Q^r((2K+3)x_r-x_r^2).
\]
For $j\le K$ the digit contribution to $jU_i-V_i$ is $x^2-sx$ with $s=2K+3-2j$ odd in $[3,2K+1]$. At the first size $T\ge s$ the digits $1,\ldots,s-1$ pair under $x\mapsto s-x$. At most $T-(s-1)/2\le 5T/6$ different outputs occur. Thus each such $j$ has at most
\[
 M(5/6)^{\lceil100\log(K+1)\rceil}\le M/(K+1)^8
\]
outputs. No uniqueness of radix representation is needed for this upper bound.

For $\kappa\le j\le H$ the contribution is $x(x-1)+2(j-\kappa)x$, strictly increasing on the allowed digits. The choice of $Q$ puts every late contribution in $[0,Q)$. Hence all late outputs at each such depth are distinct. The integers $U_i$ are distinct as well.

Let $\Delta$ have as prime divisors all primes through $4MH$ and no others. Use for each prime the least power exceeding $10(H+1)$. Put
\[
 d_i=1+\Delta(C+U_i),\qquad c_i=\Delta V_i,\qquad
 h_i(j)=d_i j-c_i.
\]
For all sufficiently large $C$, the ranges of $h_i(j)$ for different $j\le H$ are disjoint because the common linear term $(1+\Delta C)j$ dominates the finitely many perturbations.

\subsection*{Choosing the labels}
Let $B_0$ be the maximum of $H$ and all absolute values of the integers
\[
 U_i-U_{i'},\qquad (U_i-U_{i'})j-(V_i-V_{i'})
 \quad (i\ne i',\ 1\le j\le H).
\]
This number is independent of $C$. We choose $C$ so that every prime divisor of every $d_i$ exceeds $B_0$ and
\begin{equation}\label{dcontrol}
 \Omega(d_i)\le 2M/\lambda,\qquad \g(d_i,d_{i'})=1\quad(i\ne i').
\end{equation}
To see this, choose an auxiliary scale $P$ after the strings and $\Delta$ are fixed. Take $P$ large enough that $M\le(\log P)^{1/10}$, $P^{\lambda/M}>B_0$, and for all $P<C\le2P$ the shifts at different depths are separated and $1<d_i\le P^2$.

For every prime $p\le P^{\lambda/M}$ exclude the residues of $C$ for which some $d_i$ is zero modulo $p$. If $p\mid\Delta$ there is no exclusion. Otherwise $C\equiv-U_i-\Delta^{-1}\pmod p$ is the sole excluded class for row $i$. There are at most $M$ classes in total and $p>4MH$. Lemma~\ref{band} therefore supplies a surviving $C$. Here the sieve acts on $C$ alone, without any upper bound of $3P$ on the labels. Each prime factor of $d_i$ exceeds $P^{\lambda/M}$, so comparing $d_i$ with $P^2$ proves the first bound of \eqref{dcontrol}. A common prime of two labels would be coprime to $\Delta$ and divide $U_i-U_{i'}$. This is a nonzero integer of absolute value at most $B_0$, which proves the second bound. Fix this $C$ permanently. The later variable $X$ is independent of this auxiliary scale.

\subsection*{One progression for each word}
We want to represent an arbitrary $\xi\in\{0,1\}^M$. First fix the following data independently of $\xi$. Choose a cutoff larger than $a$, $\Delta\prod_i d_i$, and every absolute difference between shifts $h_i(j)$ through $H$. Apply Lemma~\ref{min} successively for $i=1,\ldots,M$, increasing the cutoff beyond all previously chosen primes. This gives pairwise coprime $v_i$, each with at most $t_0t$ prime factors. Denote the last cutoff by $z_{\max}$.

Fix $W=\Delta\prod_i d_i^2$. Impose $n\equiv c_i\pmod{d_i^2}$ for every $i$. For each prime power $p^e\parallel\Delta$ with $p\mid a$ take $n\equiv1\bmod p^e$. Otherwise take $n$ congruent to either $1$ or $2$ modulo $p^e$, choosing one for which $p\nmid n+\kappa$. For every $j\ge1$ this gives
\[
 a_j=\g(n+j,\Delta)\mid(j+1)(j+2), \qquad a_\kappa=a.
\]
Indeed $\nu_p(\kappa+1)=\nu_p(a)$ for $p\mid a$, all of which divide $\Delta$ for large $K$. Through $H$ the valuations are exact since each $p^e>H+2$.

For each $i$ with $\xi_i=1$ impose also
\[
             n+h_i(\kappa)\equiv p\pmod{p^2}\qquad(p\mid v_i).
\]
All these congruences specify one residue class by the Chinese remainder theorem, with modulus $W'=W\prod_{\xi_i=1}v_i^2$. Put
\[
 m_i=(n-c_i)/d_i,\qquad y_i(j)=n+h_i(j)=d_i(m_i+j),\qquad
 w_i(j)=\frac{y_i(j)}{\g(y_i(j),W')}.
\]

\subsection*{Which factors are fixed?}
For $1\le j\le H$ write $I_i(j)=\{l:h_l(j)=h_i(j)\}$. We claim
\begin{equation}\label{row}
 m_i+j=a_j\left(\prod_{\substack{l\in I_i(j)\\l\ne i}}d_l\right)
      v_i^{\,\xi_i\ind_{\{j=\kappa\}}}\,w_i(j),
 \qquad \g(w_i(j),W')=1 .
\end{equation}
First $y_i(j)\equiv n+j\bmod\Delta$. Next $d_i\mid m_i$ and each prime of $d_i$ exceeds $H$. Hence $d_i$ occurs in $y_i(j)$ to precisely its prescribed prime exponents, even if $d_i$ is composite or divisible by a square. For $l\ne i$, modulo each prime of $d_l$ one has
\[
 y_i(j)\equiv\Delta\big((U_i-U_l)j-(V_i-V_l)\big).
\]
By the bound $B_0$ this vanishes only for identical shifts, when the valuation follows from row $l$. Finally, a prime of a marked $v_l$ occurs once at $(l,\kappa)$ and nowhere else through $H$, by the shift differences and the choice of the cutoff. Dividing by $d_i$ proves \eqref{row}.

For $j\le K$ the product preceding $w_i(j)$ in \eqref{row} is a fixed divisor $g_{ij}$ of $W$, independent of both the word and the sample. Equal shifts give the same $w_i(j)$ in a given sample. At $j\ge\kappa$ there is only one row per shift. In particular the marked arguments are $av_iw_i(\kappa)$, while every other argument through $H$ at these late depths equals $a_jw_i(j)$.

\section{Choosing the samples and recovering the word}\label{sieve}
Fix $K$ and all the preceding choices. For each word take $X<n\le2X$ in its prescribed class, writing $n=n_*+W'u$. This gives at least $X/W'-1$ consecutive parameters, at least $X^{0.98}$ eventually. All shifts are fixed affine functions of $j$, so $1\le y_i(j)\le3X$ through $\sqrt X$ for large $X$. The $m_i$ are positive integers. Sift the $M$ rows as in Section~\ref{grid} at scale $X$, with slope $W'$. The number of survivors is at least $X\exp(-C_K(\log\log X)^2)$ for large $X$ by Lemma~\ref{band}, increasing $C_K$ to absorb the fixed progression length factor. Since the word set is finite at fixed $K$, the same bound and threshold work for every word.

\subsection*{Square factors and exceptional divisors}
For large $X$ we have $J>H$. For $j\le\kappa$ all prime factors of $w_i(j)$ exceed $X^\rho$ with $\rho=\lambda/(M\kappa^4)$. Indeed \eqref{row} gives coprimality with $W'$, which contains the primes through $2MH$, and all remaining primes up to $z_j$ are excluded. Take $X^\rho$ larger than $z_{\max}$ and every prime of every $W'$.

If $p^2\mid w_i(j)$ then $p\nmid W'$ and $p^2\mid y_i(j)$ imposes one congruence on $u$ modulo $p^2$. Before sifting, the total number lost to such squares is at most
\[
 M\kappa\sum_{X^\rho<p\le\sqrt{3X}}(X/p^2+1)
 \ll M\kappa(X^{1-\rho}+\sqrt X).
\]
This is a vanishing fraction of the survivors. Also, at all these positions,
\[
 \Omega(m_i+j)\le \Omega(W')+2/\rho
\]
eventually, by $w_i(j)\le3X$ and \eqref{row}. Each $m_i+j$ is injective in $u$. Applying \eqref{layercost} at this fixed bound, rounded up, discards another vanishing fraction and ensures that no $m_i+j$ through $\kappa$ has an exceptional divisor exceeding $X^\rho$. This single discard will control both the signs at the marked positions and the values on the first $K$ levels.

\subsection*{Absolute estimates for the other terms}
Work on the original sifted sample, before both discards. With the word fixed, set
\begin{align*}
 \Sigma_\tau&=\sum_i\sum_{j\le\kappa,\ j\ge1}\tau(w_i(j)),\\
 \mathcal T&=\sum_{\xi_i=0}|F_f(m_i+\kappa)|
     +\sum_i\sum_{j>\kappa} b^{\kappa-j}|F_f(m_i+j)|.
\end{align*}
We show that $\E(\Sigma_\tau+\mathcal T)<\sqrt t/4$ for sufficiently large $K$ and then all sufficiently large $X$. The marked coefficient itself is excluded from $\mathcal T$.

For $\Sigma_\tau$, coprimality in \eqref{row} and Lemma~\ref{divavg} give $\E\Sigma_\tau\ll M^5\kappa^{11}$. For the terms of $\mathcal T$ with $\kappa\le j\le H$ (only rows with $\xi_i=0$ at $j=\kappa$, and every row thereafter),
\[
 \E|F_f(m_i+j)|\le B\tau(a_j)\E\tau(w_i(j))
                 \ll B M^4(j+2)^{12}.
\]
Hence these positions contribute $O(BM^5(\kappa+2)^{12})$ to the expectation by summing the geometric weights. Both bounds are $t^{o(1)}$.

For $j>H$ set $G=\g(y_i(j),W')$, constant on the progression. Since $h_i(j)\equiv j\bmod\Delta$ at every depth, \eqref{dcontrol} and $\Omega(v_i)\le t_0t$ give
\[
 \log\tau(G)\le 2\log(j+2)+(4M^2/\lambda+2Mt_0t)\log2.
\]
Indeed the part away from $\Delta$ divides $\prod_i d_i^2 v_i^2$ and $\tau(x)\le2^{\Omega(x)}$. For $H<j\le J$, the unrestricted gcd factor in Lemma~\ref{divavg} gives
\[
 \E|F_f(m_i+j)|\le B\tau(G)\E\tau(w_i(j))
              \ll B\tau(G)^3 M^4j^{10}.
\]
The logarithm of this bound divided by $j$ tends to zero uniformly for $j>H$ as $K$ grows, since $M^2+Mt_0t=o(t^2)=o(H)$ and $\log(j+2)/j$ tends to zero. Thus the bound is at most $2^{j/2}$ for large $K$. With $\theta=\sqrt2/b<1$ the total here is $O(Mb^\kappa\theta^H)=o(1)$.

For $J<j\le\sqrt X$, the first estimate of Lemma~\ref{divavg} gives $O(2^{j/2}(\log X)^2)$ by the same bound on $G$. The cost $O(Mb^\kappa(\log X)^2\theta^J)$ tends to zero for fixed $K$, since $J\ge100\log\log X$. For $j>\sqrt X$ use $B(3X+j)$ in the geometric tail. This proves the claimed expectation estimate.

\subsection*{The two possible tails}
Markov's inequality and the two discards leave a sample for each word with $\Sigma_\tau+\mathcal T\le\sqrt t$. Squarefreeness implies $2^{\Omega(w_i(j))}=\tau(w_i(j))\le\sqrt t$ for $j\le\kappa$, so $\Omega(w_i(j))\le L$ for large $K$.

At a marked position $v_i w_i(\kappa)$ is admissible for the cutoff used to minimize $v_i$. It is squarefree and all its primes exceed that cutoff. A divisor of $av_iw_i(\kappa)$ using a residual prime exceeds $X^\rho$, so its coefficient equals the nonnegative reference value. A divisor using only primes of $a$ and $v_i$ is already covered by admissibility whenever it uses a prime of $v_i$. No sign restriction on the divisors of $a$ is needed. By Lemma~\ref{min},
\[
 t-A_0\le F_f(m_i+\kappa)\le
 U_*:= A_0+(t+A_0)(1+t_0t+L)^{L+1}.
\]
In particular $\log U_*=O(K^{1/4}(1+K^{1/3}))=o(K)$.

Put $R_i=b^\kappa T_K(m_i)/D$. We have obtained
\[
 \begin{array}{ll}
 |R_i|\le\sqrt t &(\xi_i=0),\\
 t-A_0-\sqrt t\le R_i\le U_*+\sqrt t &(\xi_i=1).
 \end{array}
\]
For large $K$ the second interval starts above $\sqrt t$, and $D b^{-\kappa}(U_*+\sqrt t)<1/2$. After rescaling, both intervals lie in $(-1/2,1/2)$ and are disjoint. Reduction modulo one is injective on this interval, including for negative tails. Thus \eqref{residue} recovers each bit from the corresponding first $K$ coefficients.

\subsection*{Counting the possible early coefficients}
At a fixed depth $j\le K$ group rows with equal shift. In one sample let $w$ be their common cofactor. Record just the colours of its prime factors in increasing order. All primes of $g_{ij}$ precede those of $w$. Every divisor $uv$ with $u\mid g_{ij}$ and $1<v\mid w$ exceeds $X^\rho$ and is outside $Z$. Therefore
\[
 F_f(m_i+j)=F_f(g_{ij})+
    \sum_{u\mid g_{ij}}\ \sum_{\substack{v\mid w\\v>1}} f_0(uv).
\]
The first term is fixed for that row and depth across all words. Since $w$ is squarefree, the inner sum is obtained by concatenating the known data of $u$ with each nonempty subsequence of the recorded list, giving exponent one to its entries. Distinct sets of positions are counted separately even if the resulting colour lists coincide.

There are at most $(q+1)^L$ lists after padding by blanks. There are at most $M/(K+1)^8$ groups at each depth. Hence the base-two logarithm of the number of possible arrays of early coefficients is at most
\[
             \frac{KM}{(K+1)^8}\,L\log_2(q+1)=o(M).
\]
But the arrays recover $2^M$ different words. This contradiction rules out rationality for infinite support. A finite sum is rational, completing the proof of Theorem~\ref{weighted}.\qed

\section{Discrepancies on every sufficiently large scale}
The proof gives a restriction on the location of the discrepancies. We state it separately to distinguish the quantifiers from those in \eqref{layers}.
\begin{proposition}\label{windows}
Let $f_0$ be a bounded nonnegative ordered rule, let $f$ be bounded and integral with infinite support, and suppose $L_b(f)$ is rational. Put $Z=\{d:f(d)\ne f_0(d)\}$. There exist $s\in\N$, $0<\eta<1$ and $C>0$ such that for every sufficiently large $Y$,
\[
 \sum_{\substack{Y^\eta<d\le Y\\d\in Z,\ \Omega(d)\le s}}\frac1d
 \ \ge\ \exp\big(-C(\log\log Y)^2\big).
\]
\end{proposition}
\begin{proof}
Suppose the conclusion fails. At any stage of the proof fix $P,s,\rho,C_1$ with $P\ge1$, $\rho>0$ and $C_1>0$. Choose $0<\eta<\min(1,\rho)$ and $C>C_1$. There are arbitrarily large $Y$ violating the displayed lower bound for these parameters. Put $X=Y/(3P)$. Then $Y^\eta<X^\rho$ eventually and
\[
 X\sum_{\substack{X^\rho<d\le 3PX\\d\in Z,\ \Omega(d)\le s}}\frac1d
    =o\big(X\exp(-C_1(\log\log X)^2)\big)
\]
along those scales, since $\log\log Y\ge\log\log X$.

There are exactly two uses of \eqref{layercost}. In Lemma~\ref{clean}, $W,R_*,t_0$ are fixed before the previous product $P$ is specified. For each $P$ and cutoff choose $s$ at the stated divisor bound, $\rho=\lambda/(2R^4)$ and $C_1$ larger than the sieve loss. One sufficiently large good scale supplies a witness. The finite argument choosing $a$ requires no common scale for the different $P$. In Section~\ref{sieve}, after fixing $K$ and the labels and products, use $P=1$, the common roughness exponent there, and maxima of the layer bounds and sieve losses over the finitely many words. The other estimates hold at every sufficiently large scale. The same contradiction follows.
\end{proof}

\begin{example}
Take the constant rule $f_0=1$. Let $Y_j\to\infty$ and require
\[
       f(n)=1\qquad (Y_j^{1/j}<n\le Y_j,\ j\ge2).
\]
On all remaining indices choose arbitrary integers subject only to a common absolute bound. Then $L_b(f)$ is irrational for every integer $b\ge2$. Indeed, the prescribed intervals give infinite support. If the sum were rational, take the $\eta$ of Proposition~\ref{windows}. For $j>1/\eta$ the entire interval $(Y_j^\eta,Y_j]$ lies in the prescribed interval, so the reciprocal sum in the proposition is zero.

To see why \eqref{layers} alone does not suffice for this application, choose $Y_2>2$ and $Y_{j+1}^{1/(j+1)}>Y_j^2$. Set $f(p)=-1$ at every prime $Y_j<p\le Y_j^2$, leaving all other coefficients equal to one. At $x=Y_j^2$ these discrepancies alone number $\gg x/\log x$ by the prime number theorem. Thus \eqref{layers} fails for $s=1$ relative to the constant rule.
\end{example}

\section*{Scope of the formal verification}
The supplementary ZIP archive bearing the title of this paper contains the sources, the build script \lean{verify.sh} and the kernel replay log. The build uses Lean 4.29.0 and Mathlib at commit \lean{8a178386ffc0f5fef0b77738bb5449d50efeea95}. The SHA-256 digest of \lean{LEAN-SHA256SUMS}, the manifest of the proof sources, build files and replay log, is
\begin{center}
\footnotesize\texttt{f8f31d5757ec3bf43e19b018c6d7cdd0a432a0c612119c5a447bb9dc60f479a4}.
\end{center}
The joint replay checked 2,380 declarations across 153 modules, including the earlier Boolean development. The audit of 29 named declarations found only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} among their axiom dependencies.

 In the namespace \lean{E257.Signed}, \lean{tail\_series} gives the infinite tail identity and \lean{integer\_tails} the integral recurrence. The lemmas \lean{large\_power} and \lean{cut\_gap} verify the divisor identity and the numerical exclusion of an integer in the two-cut proof. The proofs of \lean{uniform\_packet}, \lean{supply} and \lean{marked\_bounds} check the selection of a common multiplier, the accumulation of positive terms and the signed minimum-length estimate. The lemma \lean{no\_samples} checks the final contradiction using integer differences, including negative tails.

The reduction \lean{signed\_reduction} has two explicit premises. \lean{PacketInput} supplies individual witnesses by the two cuts. \lean{RowInput} constructs the simultaneous samples from the products, including their size and coding bounds. These premises are proved here on paper only. The proofs of \lean{span\_exclusion}, \lean{independence\_iff} and \lean{example\_independence} assume the signed theorem. The archive therefore gives partial verification. It does not certify Theorem~\ref{weighted} or its applications unconditionally. The density estimate and Proposition~\ref{windows} are outside the formal development.

\appendix
\section{A sieve with divisor averages}\label{app:sieve}

We include proofs of the estimates used above. This is the band decomposition of \cite[Lemma 3]{small}, with its residue calculation separated from the argument for the affine forms. The constants below are absolute. Restore the notation $P,M,J,z_j,\lambda$ of Section~\ref{grid}. For $l\ge1$ set $z_{J+l}=z_J^{2^{-l}}$ and stop at the first endpoint below $2$. Band $k$ consists of primes in $(z_{k+1},z_k]$.

\begin{lemma}[Residue classes]\label{band}
Suppose $P$ is sufficiently large, $1\le M\le(\log P)^{1/10}$, and $I$ is an interval of at least $P^{0.98}$ consecutive integers. For each prime in band $k$ exclude any $r_p\le\min(Mk,p/2)$ residue classes. The surviving set has size $\ge |I|\exp(-C M(\log\log P)^2)$ for an absolute $C$. Under the uniform measure on it, for every integer $l\ge1$ and every class $a\bmod l$,
\[
 \Pr(u\equiv a\bmod l)\ll 2^{\om(l)}/l+P^{-3/4}.
\]
The estimates are uniform in the interval and the excluded classes.
\end{lemma}
\begin{proof}
First, for $v\ge2$,
\[
 \frac v2\sum_{p\le v}\frac{\log p}{p}
 \le\sum_{p\le v}\lfloor v/p\rfloor\log p
 \le\log(\lfloor v\rfloor!)\le v\log v .
\]
The ratio $\log z_k/\log z_{k+1}$ is at most $16$. Dividing the resulting estimate at $z_k$ by $\log z_{k+1}$ bounds the reciprocal prime sum of a band by $32$. In the last band the same bound follows from the harmonic sum since $z_k<2^{16}$. Thus $\sum_{p\text{ in band }k}r_p/p\le32Mk$.

In a model with independent uniform residues at the different primes, let $T_k$ count the primes at which a forbidden class is met. Put
\[
 V_k=\prod_{p\text{ in band }k}(1-r_p/p),\qquad
 V=\prod_k V_k,\qquad l_k=1024Mk.
\]
Since $r_p/p\le1/2$, we have $V_k\ge e^{-64Mk}$. There are $O(\log\log P)$ bands, so $V\ge\exp(-O(M(\log\log P)^2))=P^{-o(1)}$.
Define
\[
 I_k=\ind_{T_k=0},\qquad
 U_k=\sum_{r=0}^{l_k}(-1)^r\binom{T_k}{r},\qquad
 B_k=\binom{T_k}{l_k}.
\]
For $T_k>0$ the alternating sum equals $\binom{T_k-1}{l_k}$ since $l_k$ is even. Hence $0\le U_k-I_k\le B_k$. Expanding the binomial count over subsets of primes gives
\[
 \E B_k\le\frac{(32Mk)^{l_k}}{l_k!}
 \le (32e/1024)^{l_k}\le2^{-k-6}V_k.
\]
The elementary bound $l!\ge(l/e)^l$ follows by integrating $\log x$. By telescoping products of nonnegative factors,
\[
 \prod_k U_k-\sum_k B_k\prod_{j\ne k}U_j
 \ \le\ \prod_k I_k\ \le\ \prod_k U_k .
\]
Independence across bands and $\sum_{k\ge1}2^{-k-6}=1/64$ bound the expectations of the lower and upper expressions between $V/2$ and $2V$. For example the upper expectation is at most $Ve^{1/64}$ and the total subtracted expectation is at most $Ve^{1/64}/64$. These bounds hold also after omitting any subset of the primes, using the reduced product.

To transfer the bounds to $I$, expand each binomial as a sum over distinct primes and then over their forbidden classes. Each summand is one residue class by the Chinese remainder theorem, so its normalized counting error is at most $1/|I|$. If there are $s$ bands, the number of terms in either bound is at most
\[
 (1+s)\prod_k(1+Mkz_k)^{l_k}.
\]
Indeed one may encode each subset of at most $l_k$ selected prime-class pairs by a sorted list padded by blanks. The contribution of the $z_k$ to the logarithm is at most
\[
 1024\lambda\log P
 \left(\sum_{k\le J} k^{-3}+J^{-4}\sum_{l\ge1}(J+l)2^{-l}\right)
 \le 6144\lambda\log P.
\]
The remaining cost is $O(Ms^2\log(2Ms))=o(\log P)$. Since $6144\lambda=6144/200000=0.03072<1/10$, the count is at most $P^{1/10}$. The total normalized error is at most $P^{-0.88}$, giving a surviving proportion at least $V/3$ eventually.

For the additional condition modulo $l$, omit the sieve restrictions at primes dividing $l$. This enlarges the sifted set and increases the product by a factor at most $2^{\om(l)}$. Every remaining summand is coprime in modulus to $l$, so the extra condition divides its main term by $l$ without increasing the counting error. Use the upper bound and divide by $V/3$. As $P^{-0.88}/V\le P^{-3/4}$ eventually, the claimed estimate follows.
\end{proof}

\begin{lemma}[Divisor averages]\label{divavg}
Apply the exclusions of Section~\ref{grid} to $y_i(j)=n_*+Wu+h_i(j)$ with $1\le i\le M$, $W>0$ and $1\le y_i(j)\le3P$ for $1\le j\le\sqrt P$. For a fixed such form let $G=\g(y_i(j),W)$ and $w=y_i(j)/G$. Then
\[
 \E\tau(w)\ll(\log P)^2,\qquad
 \E\tau(w)\ll\tau(G)^2 M^4j^{10}\quad(j\le J).
\]
In the second bound the factor $\tau(G)^2$ may be omitted if $\g(w,W)=1$ throughout the progression.
\end{lemma}
\begin{proof}
A prime in band $k$ acts only at depths $j\le\min(k,J)$ satisfying $2Mj<p$. There are at most $M$ exclusions at each depth, hence at most both $Mk$ and $p/2$ overall. Lemma~\ref{band} applies. The gcd $G$ is constant and the affine form $w$ has coprime coefficients. Thus $l\mid w$ is impossible if $\g(l,W/G)>1$, and otherwise specifies one residue class modulo $l$.

Pairing complementary divisors bounds $\tau(w)$ by twice the number of divisors through $\sqrt{3P}$. The sum of the additive probability errors is $O(P^{-1/4})$. In the absence of further restrictions,
\[
 \sum_{l\le\sqrt{3P}}\frac{2^{\om(l)}}l
 \le\sum_{l\le\sqrt{3P}}\frac{\tau(l)}l
 \le (1+\log(3P))^2.
\]
For $j\le J$, exclude from this sum all $l$ with a prime factor $2Mj<p\le z_j$ outside $W$. The local factor for a remaining prime is
\[
 1+\sum_{r\ge1}2p^{-r}=1+\frac2{p-1}\le(1-1/p)^{-2}.
\]
A prime of $W$ that can divide $w$ must divide $G$, since it cannot divide $W/G$. Such primes contribute at most $3^{\om(G)}\le\tau(G)^2$ in total, or $1$ under the coprimality assumption. For other primes through $2Mj$ the product is at most $(2Mj)^2$, by extending to all integers from $2$ to $2Mj$.

For completeness write $\Pi(v)=\prod_{p\le v}(1-1/p)^{-1}$. Expanding gives $\Pi(v)\ge\log v$ for $v\ge2$. For $\sigma=1+1/\log v$, the logarithm of the ratio of $\Pi(v)$ to the product with $p^{-1}$ replaced by $p^{-\sigma}$ is at most
\[
 \sum_{p\le v}\frac{1-p^{1-\sigma}}{p-1}
 \le\frac2{\log v}\sum_{p\le v}\frac{\log p}{p}\le4 .
\]
The product with $p^{-\sigma}$ is at most $\sum_{n\ge1}n^{-\sigma}\le1+\log v$, so $\Pi(v)\ll\log v$. The primes above $z_j$ now contribute at most $(\Pi(3P)/\Pi(z_j))^2\ll M^2j^8$, since $z_J\to\infty$ uniformly. Multiplying these bounds proves the lemma.
\end{proof}

\par\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}